\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[hidelinks,pdfauthor={Stuart Hadfield},pdftitle={Pouzet's transversal problem for pairs}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\calclayout
\title[Pouzet's transversal problem for pairs]{Pouzet's transversal problem for pairs}
\DeclareRobustCommand{\authorlink}[1]{\href{https://orcid.org/0000-0002-4607-3921}{#1}}
\author[Stuart Hadfield]{\authorlink{Stuart Hadfield}\textsuperscript{*}}
\dedicatory{\normalfont\small USRA Research Institute for Advanced Computer Science\\[1pt]
\footnotesize\href{mailto:shadfield@usra.edu}{\texttt{shadfield@usra.edu}}}
\date{28 December 2026. Revised 30 December 2026}
\thanks{\raggedright \textsuperscript{*}This note was generated with OpenAI ChatGPT through highly interactive, author-directed development and review. AI-assisted checks are not independent peer~review~or~formal~verification.}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ch}{\operatorname{char}}
\begin{document}
\begin{abstract}
We answer Cameron's 2008 question about Pouzet's bounds for pairs. Let $P,Q$ be nonzero field-valued functions on unordered pairs of distinct points. On any four points, let $A$ run over the six pairs and let $B$ be the remaining pair. Suppose the six products $P(A)Q(B)$ sum to zero. Draw an edge wherever either function is nonzero. How many vertices suffice to meet every edge? The sharp uniform bound in characteristic zero is eight, one more than Pouzet's general lower bound. Seven suffice over $\mathbb R$, but eight are needed over $\mathbb C$. Outside characteristics two and three, the only graph requiring eight is a pair of disjoint five-cliques, up to isolated vertices. It occurs exactly when the field contains a primitive cube root of unity. In this range of characteristics we also classify the graphs with fractional matching number above four.
\end{abstract}
\maketitle
\vspace{-11pt}
\enlargethispage{6pt}

\section{How many points suffice?}\label{sec:problem}
Think of the points of a set $V$ as vertices. Let $P,Q$ be nonzero functions on unordered pairs of distinct points, with values in a field $K$. Draw an edge if either value is nonzero. This gives the \emph{support graph}. Suppose that for every four-point~set~$S\subseteq V$,
\begin{equation}\label{conv}
             (PQ)(S)=\sum_{\substack{T\subset S\\ |T|=2}}P(T)\,Q(S\setminus T)=0.
\end{equation}
In a star every term vanishes, since all edges meet the center. One vertex covers even an infinite star. How many suffice when nonzero terms can cancel? A \emph{transversal} (vertex cover) is a set of vertices meeting every edge. Let $\tau_K(2,2)$ be the least uniform bound on the minimum cover size, or $\infty$ if none exists.

In characteristic zero Pouzet \cite[Section~1.3.1]{p} left a gap between seven and a $5^{30}$-color Ramsey bound. Cameron \cite[``Ramsey numbers,'' PDF p.~63]{cam} asked, ``This is rather a large gap -- can it be reduced?'' The answer is seven over $\mathbb R$ and eight over $\mathbb C$.

\begin{theorem}\label{main}
For every field $K$,
\begingroup\small
\[
 \tau_K(2,2)=
 \begin{cases}
 \infty & \ch K\in\{2,3\},\\
 8 & \ch K\notin\{2,3\}\text{ and }K\text{ contains a primitive cube root of unity},\\
 7 & \text{otherwise}.
 \end{cases}
\]
\endgroup
In the finite cases, eight vertices are needed exactly for two disjoint five-cliques up to isolated vertices.
\end{theorem}

In an orbit algebra the functions are invariant under a permutation group. For instance, if $P,Q$ on pairs of integers are invariant under translations, any edge can be translated off any finite set. In characteristic zero any finite bound therefore rules out \eqref{conv} for such functions. Pouzet used this principle to prove Cameron's orbit algebra conjecture \cite[Sections~1.1--1.3]{p}.

An $r$-set is a set of $r$ elements. For nonzero functions $P,Q$ on $p$-sets and $q$-sets, respectively, generalize \eqref{conv} by summing over the $p$-subsets of each $(p+q)$-set. The \emph{support} of a function consists of the sets on which it is nonzero. Let $\tau(p,q)$ be the least uniform bound, over all fields of characteristic zero, on the number of points needed to meet every set in either support when $PQ=0$. Pouzet \cite[Theorems~1.3, 3.4 and Lemma~4.1]{p} proved finiteness and the lower bound $(p+1)(q+1)-2$ for $p,q\ge1$, sharp for $p=1$. For pairs this gives seven, but Theorem~\ref{main} gives $\tau(2,2)=8$. Khrulev \cite[p.~49]{kh} proves finiteness for each instance but gives no uniform estimate.

In characteristics two and three take both functions identically one. Then \eqref{conv} holds since $6=0$ in $K$, and the complete graph can have any size. Henceforth assume $\ch K\notin\{2,3\}$.

\para{Seven cover vertices.}
In Pouzet's example \cite[Example~4.4]{p}, scale the first function by $-2$. On each of two disjoint four-sets give the three perfect matchings (partitions into two pairs) weights $1,1,-2$ for $P$. Set $Q=1$ across the two sets. All other values are zero. Only a four-set split three to one can contribute to \eqref{conv}, and the three edge weights on any internal triangle sum to zero. The graph is $K_8$, where $K_r$ is the complete graph on $r$ vertices. A minimum cover omits one vertex.

\para{Eight cover vertices.}
With commuting variables satisfying $x_i^2=0$, write $P=\sum_{\{i,j\}\subseteq V}P_{ij}x_ix_j$, where $P_{ij}=P(\{i,j\})$, and similarly for $Q$. Intersecting pairs give zero, so each coefficient of $PQ$ is the finite sum in \eqref{conv}, even for infinite $V$. For a primitive cube root $\omega\in K$ ($\omega^3=1$, $\omega\ne1$), let
\begin{equation}\label{five}
 \begin{aligned}
 D={}&x_0(x_1+x_2+x_3+x_4)\\
     &+(x_1x_2+x_3x_4)+\omega(x_1x_3+x_2x_4)+\omega^2(x_1x_4+x_2x_3).
 \end{aligned}
\end{equation}
The second line assigns $1,\omega,\omega^2$ to the three perfect matchings on $\{1,2,3,4\}$. In $D^2$ the coefficients involving $x_0$ are $2(1+\omega+\omega^2)$ and the remaining coefficient is $2(1+\omega^2+\omega^4)$. Thus $D^2=0$. We call a quadratic $F$ \emph{square-zero} if $F^2=0$. For a disjoint copy $E$, take
\[
                   P=D+E,\qquad Q=D-E .
\]
Then $PQ=D^2-E^2=0$, and each clique needs four cover vertices. We call \eqref{five} and its images under relabeling, nonzero variable scalings and nonzero scalar multiplication \emph{five-point blocks}.

\enlargethispage{13pt}
\para{Proof idea.}
Suppose every cover needs at least eight vertices. Discard isolates and label each pair by $a_{ij}=(P_{ij},Q_{ij})$. The \emph{row} at $v$ consists of the $a_{vi}$ for $i\ne v$. Its rank is the dimension of their span.

A rank-one row lets us reverse the construction. We recover $P$ and a multiple of $Q$ as the sum and difference of two square-zero quadratics. Each needs at most four cover vertices, with equality only for a five-point block.

If all rows have rank two, nonadjacency partitions the vertices into classes. Choosing one vertex from each gives a clique, and we show that no clique has more than eight vertices. Since at least nine vertices remain, two lie in the same class. Comparing their rows leads to a contradiction.

\para{A stronger statement.}
A fractional matching assigns nonnegative real weights to finitely many edges, with total weight at each vertex at most one. Its weight is the sum over edges. Write $\nu^*$ for the supremum of these weights and $\tau$ for the minimum cover size. Since each edge meets a cover, $\nu^*\le\tau$.

\begin{theorem}\label{structure}
If $\tau\ge8$ or $\nu^*>4$, then for some $\lambda\ne0$,
\[
           P=D+E,\qquad Q=\lambda(D-E),
\]
where $D$ is a five-point block and $E^2=0$. Either $E$ is another five-point block sharing at most one vertex with $D$, or $E$ is supported on four vertices disjoint from $D$ and contains two disjoint edges.
\end{theorem}

Conversely, all these graphs have $\nu^*>4$. Give weight $1/2$ to each edge of a five-cycle in $D$. On the remaining vertices use two disjoint edges of weight one, or another half-weighted five-cycle.

On four vertices, two edges are \emph{opposite} if they are disjoint. The identity $E^2=0$ says that the three products of weights on opposite edges sum to zero. Since $E$ contains disjoint edges, one product is nonzero and hence so is another. This gives a four-cycle, $K_4$ minus an edge or $K_4$. All occur. For the first two take products $1,-1,0$ and give either both or just one of the edges in the last matching weight zero. For $K_4$ take products $1,1,-2$, for example by assigning $-2$ to just one edge and $1$ to the rest.

Together with the two arrangements of five-cliques this gives exactly five graphs up to isolates when $\omega$ exists. Only the disjoint five-cliques need eight vertices. Hence Theorem~\ref{structure} proves Theorem~\ref{main} and gives the sharp bound on $\nu^*$, five when $\omega$ exists and four otherwise. In the latter case a perfect matching in the $K_8$ example gives four.

\para{Guide to the proof.}
Section~\ref{sec:linear} describes the possible square-zero quadratics. On a first reading, one can defer the proofs in Section~\ref{sec:clique}. All we need from that section is the pairing $h$ defined at the outset and the fact that there is no nine-clique (Lemma~\ref{nine}). In Section~\ref{sec:structure} we use this fact to force a rank-one row (Lemma~\ref{rank}) and then recover the decomposition in Theorem~\ref{structure}.

\section{Linear annihilators and square-zero quadratics}\label{sec:linear}
We first bound the cover size of the graph of a single quadratic $F$. Its edges are the pairs with nonzero coefficient. The restriction $F|_X$ sets all variables outside $X$ to zero. We say that $F$ \emph{survives} on $X$ if $F|_X\ne0$. A \emph{linear annihilator} of $F$ is a linear form $\ell$ with $\ell F=0$. The variables with nonzero coefficient in $\ell$ are its \emph{active} variables. They form its support $\supp\ell$.

The injectivity in Lemma~\ref{lin} follows after scaling and restriction from Wilson's diagonal form for inclusion matrices \cite[Theorem~2]{wil}. For the first power in characteristic zero, see also Pouzet \cite[Theorem~3.3]{p}. We give a short proof.

\begin{lemma}\label{lin}
For $d=1,2$ and $0\le k\le2$, multiplication by the $d$th power of a linear form is injective in degree $k$ if the form has at least $2k+d$ active variables.
If a nonzero quadratic has a nonzero linear annihilator, its graph has $\tau\le3$ and $\nu^*\le2$.
\end{lemma}
\newpage
\begin{proof}
For injectivity suppose $\ell^d F=0$ with $F$ homogeneous of degree $k$. We may restrict to a finite set containing enough active variables and the indices of any putative nonzero coefficient of $F$. Scale the active variables to make the linear form $\ell$ their sum and compare coefficients in the other variables. This reduces the degree to at most $k$, so it suffices to treat only active variables. Now $\ell^d F=0$ says the coefficients of $F$ sum to zero on every $(k+d)$-set, since $d!$ is invertible. For $k>0$ subtract two equations differing in one vertex. On the remaining variables the differences of coefficients sum to zero on each $(k-1+d)$-set. Induction from $k=0$ shows that single replacements preserve the coefficients. They all vanish since $\binom{k+d}k$ is invertible.

If $\ell F=0$ with $\ell,F\ne0$ and $F$ quadratic, injectivity gives $|\supp\ell|\le4$. An edge outside $\supp\ell$ would give a nonzero term upon multiplication by any active variable, with no other term to cancel it. If $|\supp\ell|\le2$, this gives a cover of size at most two. Otherwise the coefficient of each outside variable gives a linear form killed by $\ell$, hence zero. All edges then lie on at most four vertices. All but one of these vertices cover the edges, and the total fractional matching weight is at most $4/2$. The weighted $K_4$ in Pouzet's example attains both bounds, with the sum of its variables as annihilator.
\end{proof}

In particular, if just one of $P,Q$ survives on a set $X$, the induced graph has $\tau\le3$ and $\nu^*\le2$. Indeed, expand the form that vanishes on $X$ in the variables outside $X$. Among monomials in these variables with nonzero coefficient, choose one of least degree. Its coefficient annihilates the surviving restriction by \eqref{conv}. It must be linear since it cannot be a nonzero scalar.

\begin{lemma}\label{sq}
A nonzero quadratic $F$ with $F^2=0$ is a five-point block or satisfies $\tau\le3$ and $\nu^*\le2$. In the latter case, if it contains two disjoint edges then all edges lie on their four endpoints. A five-point block has no nonzero linear annihilator.
\end{lemma}
\begin{proof}
If some vertex $v$ has at least five neighbors, choose such a vertex. Otherwise choose $v$ of maximum degree. Write $F=x_v\ell+R$ with $\ell,R$ independent of $x_v$. The terms of $F^2$ containing $x_v$ give $2\ell R=0$, so the neighbors of $v$ cover all edges. At degree at least five, injectivity gives $R=0$ and the graph is a star.

If all degrees are at most two, the only case to check is that of two disjoint edges. Their product requires a second matching on their four endpoints to cancel it. This gives a four-cycle. Its vertices already have degree two, so any further edge would give an uncancelled product with a cycle edge.

At degree three or four, $R$ is confined to the neighbors of $v$ by the proof of Lemma~\ref{lin}. With three neighbors the graph lies on at most four vertices. If $R=0$ it is a star. Suppose now that $v$ has four neighbors and $R\ne0$. Scale the variables so that $\ell$ is their sum. The coefficients of $R$ sum to zero on each triangle. Adding two triangle equations and subtracting the other two shows that opposite edges have equal weights. Write $a,b,c$ for these three values. The triangle equations give $a+b+c=0$, while $R^2=0$ gives $a^2+b^2+c^2=0$. Thus $a^2+ab+b^2=0$, so $ab\ne0$ and $a/b$ is a primitive cube root of unity. Rescaling $R$ to give weights $1,\omega,\omega^2$ and compensating at $v$ gives \eqref{five} up to relabeling. Its fractional matching of weight $5/2$ rules out a linear annihilator by Lemma~\ref{lin}.
\end{proof}

\newpage
\section{The nine-vertex obstruction}\label{sec:clique}
We now show that no nine vertices can be pairwise adjacent (Lemma~\ref{nine}). Suppose otherwise and fix the eight edge labels at one of these vertices, the \emph{center}. The equations through the center are linear in the remaining labels. We use the quadratic equations away from the center to force a missing edge.

For $u,v\in K^2$ put $h(u,v)=u_1v_2+u_2v_1$. Orthogonality refers to $h$, so $a^\perp=\{b:h(a,b)=0\}$. Equation~\eqref{conv} says that the three pairings of opposite edge labels sum to zero. Group the eight labels at the center by \emph{direction}, the line each spans in $K^2$. We start with the linear equations when removing one position leaves at most three labels in any direction. Subscripts on linear forms denote coefficients.

\begin{lemma}\label{pencil}
Suppose $\ell,m$ are linear forms on eight variables with all $(\ell_i,m_i)$ nonzero. Let $(\ell_1,m_1)=(1,0)$. Among positions $2,\ldots,8$ assume that no direction occurs more than three times. If quadratics $U,V'$ satisfy $\ell U+mV'=0$, then
\[
       U=mH,\qquad V'=-\ell H+W,\qquad mW=0
\]
for some linear $H$. The remainder $W$ is zero unless the first direction occurs four times, in which case $W$ is supported on the other four positions.
\end{lemma}
\begin{proof}
Write $\ell=x_1+\ell_0$, $U=U_0+x_1U_1$ and $V'=V_0+x_1V_1$, separating the first variable. Comparing coefficients gives
\[
 U_0=-\ell_0U_1-mV_1,\qquad \ell_0^2U_1=m(V_0-\ell_0 V_1).
\]
On the remaining seven positions write $u_i=(U_1)_i$. For positions $i,j$ in different directions set
\[
       d_{ij}=\ell_i m_j-\ell_j m_i,\qquad
       b_{ij}=(u_i m_j-u_j m_i)/d_{ij}.
\]
Call such a pair \emph{unequal}. To eliminate $m$ from the second identity, choose three disjoint unequal pairs. Replace $x_i,x_j$ by $m_j y/d_{ij},-m_i y/d_{ij}$ using a different square-zero variable $y$ for each pair. Set the unused variable to zero. This substitution defines a ring homomorphism since each image has square zero. It kills $m$ and sends $\ell_0$ to the sum of the three new variables. Comparing the coefficient of their product in $\ell_0^2U_1$ gives twice the sum of the three $b_{ij}$, so that sum is zero.

The seven positions have at least three direction classes and at most two classes of size three. Take a triple meeting every class of size three. The other four positions have at most two per class. Space them evenly around a circle with equal directions consecutive and pair diametrically opposite positions. Fix these two unequal pairs and vary the third within the triple. By the zero-sum identity all unequal pairs in the triple have the same $b_{ij}$.

Take representatives $i,j$ of the two largest classes. Every triple containing both qualifies. Fix $k$ in a third class. Then $b_{ij}=b_{ik}=b_{jk}$. Changing $i$ leaves $b_{jk}$ fixed, and changing $j$ leaves $b_{ik}$ fixed. Thus all representative pairs have a common value. Allowing any third position extends this value to all unequal pairs touching either~class.

\newpage
If an unequal pair lies outside both largest classes, at most one class has size three. Adjoin a representative of the largest class to get a qualifying triple and the same value again. Dropping any position leaves six, which can be paired by taking opposite positions as above. Three times the common value is zero, so it vanishes.

The support of $m$ contains at least four positions in at least two directions. Since $b_{ij}=0$ for unequal pairs, $u_i/m_i$ is constant there. Pairing with this support gives $u_i=0$ elsewhere. Thus $U_1=\alpha m$. Substitution gives $U=mH$ for $H=\alpha x_1-\alpha\ell_0-V_1$. Now $W=V'+\ell H$ satisfies $mW=0$. The claim about $W$ follows from Lemma~\ref{lin}.
\end{proof}

\begin{lemma}\label{nine}
The graph contains no nine-clique.
\end{lemma}
\begin{proof}
Restrict to a putative nine-clique. Both forms survive by Section~\ref{sec:linear} since the clique needs eight vertices in a cover. Fix a center as above.

\para{Five or more in a direction.}
Scale five corresponding variables so their vectors equal a common vector $a$. On these five vertices the edge pairings with $a$ sum to zero on each triangle. Lemma~\ref{lin} makes all these pairings zero. If $h(a,a)=2a_1a_2=0$, then $a^\perp=Ka=\operatorname{span}_K\{a\}$ is a coordinate axis. Only one form survives on a six-clique, impossible by Section~\ref{sec:linear}.

Otherwise the internal edge vectors are $c_{ij}b$, where $b$ spans $a^\perp$ and $h(b,b)\ne0$. Thus \eqref{conv} on these five vertices gives $D^2=0$ for the quadratic $D$ with coefficients $c_{ij}$. Every $c_{ij}$ is nonzero, so the graph of $D$ is $K_5$ and requires four cover vertices. Lemma~\ref{sq} therefore makes $D$ a five-point block. For a vertex $z$ outside the six, the equations on $z$ and three of the five give
\[
                    D\sum_i h(b,a_{zi})x_i=0 .
\]
A five-point block has no nonzero linear annihilator. Hence $a_{zi}=u_i a$ with every $u_i\ne0$. Let $t$ be the pairing of the center--$z$ edge with $b$. On the center, $z$, $i$ and $j$, equation~\eqref{conv} reads
\[
            t c_{ij}+h(a,a)(u_i+u_j)=0.
\]
If $t=0$ then the five nonzero $u_i$ sum to zero in pairs, an impossibility. Thus $D$ is proportional to $(\sum x_i)(\sum u_i x_i)$. Its square can vanish only if the pair products $u_i u_j$ sum to zero on every four-set. Summing gives zero total pair sum, since each pair occurs three times. Subtracting the equation omitting $i$ yields $u_i\sum_{j\ne i}u_j=0$. All five $u_i$ must be equal, contradicting $4u_i\ne0$.

\para{At most four in any direction.}
Choose a basis $a,b$ with $a$ an incident vector in a most frequent direction. Write the label from the center to $i$ as $\ell_i a+m_i b$, defining linear forms $\ell,m$. On the other eight vertices define quadratics by $U_{ij}=h(a,a_{ij})$ and $V'_{ij}=h(b,a_{ij})$. Put $A=h(a,a)$, $B=h(b,b)$ and $C=h(a,b)$.

\newpage
Let $G=\left(\begin{smallmatrix}A&C\\C&B\end{smallmatrix}\right)$ be the Gram matrix of $a,b$. If $[v]_{a,b}$ is the coordinate column of $v$ in this basis, then
\[
 p(v)=\begin{pmatrix}h(a,v)\\h(b,v)\end{pmatrix}=G[v]_{a,b},\qquad
 h(v,w)=p(v)^{\mathsf T}G^{-1}p(w).
\]
The equations through the center give the first identity below. Since $p(a_{ij})=(U_{ij},V'_{ij})^{\mathsf T}$, the left side of the second is $2\det(G)$ times $PQ$ restricted to the other eight vertices. Thus
\begin{equation}\label{eq:gram}
       \ell U+mV'=0,\qquad BU^2-2CUV'+A(V')^2=0,\qquad AB-C^2\ne0.
\end{equation}
Since $G$ is invertible, $U_{ij}=V'_{ij}=0$ would mean a missing edge.

We use the following observation twice. On four variables with sum $s$, a linear form $L$ satisfying $sL^2=0$ has at most one nonzero coefficient. With two or three nonzero coefficients, use a triple containing exactly two of them. With four nonzero coefficients, division by each triple product gives zero sums of reciprocals on every triple, which is impossible.

\para{At most one class of size four.}
List the position with label $a$ first. Every remaining class has size at most three, so Lemma~\ref{pencil} applies. If $W=0$, two zero coefficients of $H$ would leave a missing edge. Thus $H$ has at least seven active variables, and Lemma~\ref{lin} lets us cancel $H^2$ in \eqref{eq:gram}, giving $Bm^2+2C\ell m+A\ell^2=0$. The incident vectors are pairwise orthogonal. Two span $K^2$, leaving no nonzero vector orthogonal to both.

If $W\ne0$, the first direction occurs four times. Scale these four variables so that $\ell=s+\ell_{\rm out}$, where $s$ is their sum and $\ell_{\rm out}$ uses the other four variables. Write $H=L+M$ with $L$ on the first group and $M$ on the second. Put $T=A\ell_{\rm out}+Cm$, nonzero since the four outside directions do not all coincide. Terms of degrees four and three in the first group in \eqref{eq:gram} give
\[
        A s^2L^2=0,\qquad A s^2LM+sL^2T=0.
\]
For $A=0$ the second equation gives $sL^2=0$, so the observation gives at most one nonzero coefficient of $L$. For $A\ne0$ the pair products of its coefficients sum to zero. Set $S=\sum L_i$ and fix $j$ with $T_j\ne0$. Reading the second equation on the triple omitting $i$ and the outside variable $j$ now gives
\[
                 (S-L_i)(A M_j-T_j L_i)=0.
\]
If $S=0$, all nonzero $L_i$ coincide, so there are none since $1,2,3,4$ are nonzero in $K$. If $S\ne0$, summing gives $3SA M_j=0$, hence each nonzero $L_i$ equals $S$ and there is at most one. In each case two first-class positions with zero coefficients leave a missing edge.

\para{Two classes of size four.}
Lemma~\ref{pencil} does not apply here. Choose one vector in each direction as a basis and normalize $\ell,m$ to the sums on their groups. The bidegree $(r,s)$ counts variables from the first and second groups, respectively. Write $U_{r,s}$ for this component of $U$, and similarly for $V'$. The four components of $\ell U+mV'=0$ give
\[
 \ell U_{2,0}=mV'_{0,2}=0,\quad
 \ell U_{1,1}=-mV'_{2,0},\quad mV'_{1,1}=-\ell U_{0,2}.
\]
\newpage
\noindent In the middle equation, reduce the second-group linear forms modulo the span of $m$. By Lemma~\ref{lin}, multiplication by $\ell$ is injective on first-group linear forms. Hence $U_{1,1}=mL$ for a first-group linear form $L$, giving $V'_{2,0}=-\ell L$. Similarly $V'_{1,1}=-\ell M$ and $U_{0,2}=mM$ for a second-group form $M$. With $Z=U_{2,0}$ and $W=V'_{0,2}$ we have
\begin{equation}\label{two}
 U=m(L+M)+Z,\quad V'=-\ell(L+M)+W,\quad \ell Z=mW=0.
\end{equation}
For instance, $(UV')_{3,1}=-Z\ell M-m\ell L^2=-m\ell L^2$. Using $\ell Z=mW=0$ throughout gives
\[
\begin{array}{c|ccc}
   & U^2 & UV' & (V')^2 \\
 \hline
 (3,1) & 2mZL & -m\ell L^2 & 2\ell^2LM \\
 (1,3) & 2m^2LM & -\ell mM^2 & -2\ell MW
\end{array}
\]
Substitute each row in the second equation of \eqref{eq:gram} and divide by two to get
\begin{equation}\label{mixed}
\begin{split}
 m(BZL+C\ell L^2)+A\ell^2LM&=0,\\
 \ell(-AMW+C mM^2)+B m^2LM&=0 .
\end{split}
\end{equation}
Here $\ell^3,m^3\ne0$ since $3!\ne0$, and products of nonzero forms on disjoint variables are nonzero.

If $A=B=0$, then $C\ne0$ and both $L,M$ have support at most one by the observation. This leaves a missing cross edge. If $M=0$, the $(2,2)$ terms give
\[
           Bm^2 L^2-2A\ell L W -2C ZW=0 .
\]
Multiplying by $m$ gives $B m^3 L^2=0$. If $B\ne0$ then $L^2=0$. Otherwise $C\ne0$ and \eqref{mixed} gives $\ell L^2=0$. Either way $L$ has support at most one, again impossible. For $L=0$ swap the groups, taking $(L,M)$ to $(-M,-L)$.

Thus $L,M\ne0$ and we may take $A\ne0$ by symmetry. Reduce the first equation of \eqref{mixed} modulo the span of $m$ in the second group. Since $\ell^2L\ne0$ by Lemma~\ref{lin}, we get $M=v m$ with $v\ne0$. The second equation gives $v m^3(Cv\ell+B L)=0$, hence $Cv\ell+B L=0$. Nonsingularity forces $B\ne0$, so $L=u\ell$ with $u\ne0$. Since $\ell Z=0$, the first equation now gives $Cu+Av=0$. Together with $Bu+Cv=0$ this contradicts $AB-C^2\ne0$.
\end{proof}

\section{The support graph and proof of Theorem~\ref{structure}}\label{sec:structure}
We now use the clique bound to find a rank-one row. The common direction of its nonzero entries tells us how to split $P$ and $Q$. Discard isolates and suppose $\tau\ge8$ or $\nu^*>4$. On at most eight vertices $\tau\le7$ and $\nu^*\le4$. Thus at least nine vertices remain. Since $\nu^*\le\tau$, no four vertices cover all edges.

\begin{lemma}\label{rank}
Under these assumptions the rows cannot all have rank two.
\end{lemma}
\begin{proof}
Suppose all rows have rank two. By \eqref{conv} the label between two nonneighbors of $v$ is orthogonal to the entire row at $v$, hence zero. Thus nonadjacency, including equality, is an equivalence relation. The graph is complete multipartite, with these classes as parts. Lemma~\ref{nine} permits at most eight parts, so some part contains two vertices.

\newpage
Fix any part $X$ with $|X|\ge2$ and put $Y=V\setminus X$. Since $Y$ covers, $|Y|\ge5$. Write $\mathbf a=(a_i)_{i\in Y}$ and $\mathbf b=(b_i)_{i\in Y}$ for the rows of two distinct vertices of $X$ restricted to $Y$. All entries are nonzero, and \eqref{conv} on these two vertices and $i,j$ gives
\begin{equation}\label{row}
                 h(a_i,b_j)+h(a_j,b_i)=0\qquad (i\ne j).
\end{equation}
To compare the two rows, we separate the case where all the diagonal pairings $h(a_i,b_i)$ vanish. We claim that either all but at most two entries of $\mathbf a$ have the same direction or
\[
                b_i=c\,S a_i \quad(i\in Y),\qquad S(u,v)=(u,-v)
\]
for a single $c\ne0$. Indeed, let $\sum_i u_i a_i=\sum_i w_i a_i=0$ be two finitely supported dependencies. Multiply $h(a_i,b_j)+h(a_j,b_i)$ by $u_i w_j$ and sum over all $i,j$. The dependencies make the sum zero, and \eqref{row} leaves only the diagonal terms, giving
\[
              0=2\sum_i u_iw_i h(a_i,b_i).
\]
If $h(a_i,b_i)\ne0$, the remaining entries of $\mathbf a$ cannot contain two disjoint pairs of linearly independent vectors. Otherwise express $a_i$ using each pair, giving two dependencies whose supports meet only at $i$. Among at least four entries without two such pairs, all but at most one lie on a line. To see this, two copies of any repeated direction could be paired with two outsiders, and if no direction repeats any four entries work. This proves the first alternative. If all diagonal pairings vanish, then $b_i=c_i S a_i$ since $S a_i$ spans $a_i^\perp$. Equation~\eqref{row} gives $c_i=c_j$ for different directions. Since the row has rank two, we can compare two entries in the same direction with a third in another direction.

\para{No part has three vertices.}
Suppose there are three rows in $X$. If the first row has a common direction at three positions, normalize its entries there to a vector $a$. Equation~\eqref{row} forces the other rows there into $a^\perp$, since their pairings with $a$ sum to zero in pairs. Comparing those two rows forces $a^\perp=Ka$. Indeed, otherwise the ratios of their coefficients on that line would sum to zero in pairs, impossible for three nonzero scalars.

Fix one of these positions and a position $j$ at which the first row leaves $Ka$. Write the entry of row $u$ at the fixed position as $c_u a$, and let $d_u$ be the pairing of $a$ with its entry at $j$. Now $d_u/c_u$ sums to zero in pairs of rows, contradicting the choice of $j$. Thus no direction occurs three times. The first alternative above is excluded. The other two rows are proportional, so \eqref{row} makes the entries of a rank-two row pairwise orthogonal, which is impossible.

\para{No part has two vertices.}
Since $X$ was arbitrary, each part has size at most two. Now $|X|=2$ and $|Y|\ge7$. If five positions $J$ have a common direction in the first row, normalize to $a$ again. The second row takes values in $a^\perp$ there. Apply Lemma~\ref{lin} to the triangle equations from each row on $J$. Each row has five nonzero entries there, so every internal edge vector is orthogonal to both directions. For distinct directions $J$ is independent, impossible. For coincident directions only one form survives on $J\cup X$. Its graph requires at least five vertices to cover, contrary to Section~\ref{sec:linear}.

\newpage
The first alternative would leave at least five entries in one direction since $|Y|\ge7$. It is therefore excluded. Write the rows as $(\ell,m)$ and $c(\ell,-m)$ in linear forms on $Y$. The two equations through the respective vertices give $\ell\,Q|_Y+m\,P|_Y=0$ and $\ell\,Q|_Y-m\,P|_Y=0$ after dividing the second by $c$. Hence
\[
                   \ell\, Q|_Y=m\, P|_Y=0 .
\]
Both multipliers are nonzero because the first row has rank two. Each restricted form has at most six edges, since a multiplier on one or two positions would give at least five entries in a common direction, and a multiplier on at least three confines a nonzero form to at most four vertices. Yet among seven vertices at most three pairs lie in the same part, so at least $21-3=18$ edges are present. This contradiction proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{structure}]
By Lemma~\ref{rank} there is a rank-one row at some $v$. Write its entries as $\ell_i a$ on its neighborhood $I$, let $d=|I|$, $X=I\cup\{v\}$, $Y=V\setminus X$ and $\ell=\sum_{i\in I}\ell_i x_i$. Every edge outside the induced graph on $Y$ meets $I$. Thus for finite $d$ we have $\tau\le d+\tau(Y)$ and $\nu^*\le d+\nu^*(Y)$, using the parameters of the induced graph. In particular $Y$ contains an edge when $d\le4$.

We first show that $h(a,a)\ne0$. Otherwise interchange the forms if necessary so only $P$ meets $v$. Then $\ell Q=0$, so $d\le4$ and $Q|_Y=0$. For $d\le2$ the restriction observation in Section~\ref{sec:linear} gives $\tau\le5$ and $\nu^*\le4$. Otherwise $Q$ is supported on $I$, and testing a nonzero edge of $Q$ with any pair in $Y$ gives $P|_Y=0$. Then $I$ covers. Both cases are impossible.

We can now split the two forms. Normalize $a=(1,\lambda)$ with $\lambda\ne0$. Taking half the sum and half the difference of $P$ and $Q/\lambda$ gives $H,G$ with
\[
        P=H+G,\qquad Q=\lambda(H-G),\qquad H^2=G^2 .
\]
Indeed, $PQ=\lambda(H^2-G^2)$. The row at $v$ cancels in $G$. Writing $H=x_v\ell+H_0$ and comparing terms containing $x_v$ gives $\ell H_0=0$. Thus $H|_Y=0$. It remains to show that the common square vanishes.

For $d\ge5$, $H_0=0$ by Lemma~\ref{lin}. For $d=3,4$, $H$ is confined to $X$. Choose an edge $yz$ in $Y$. Write $G_X=G|_X$ and put $L_t=\sum_{i\in X}G_{ti}x_i$ for $t=y,z$. Comparing the terms in $G^2=H^2$ with one or two outside variables gives
\[
        G_X L_y=G_X L_z=0,\qquad G_{yz}G_X+L_yL_z=0.
\]
Multiplying by $G_X$ gives $G_X^2=0$ since $G_{yz}\ne0$. Since $H$ is supported on $X$, restriction of $G^2=H^2$ to $X$ now gives $H^2=G_X^2=0$.

For $d\le2$ only $G$ survives on $Y$ and its restriction has square zero. Lemma~\ref{sq} gives $\tau\le d+4\le6$, so $\nu^*>4$. In a fractional matching of weight greater than four the weight in $Y$ exceeds $4-d$. It is at most $5/2$, so $d=2$. It therefore exceeds two, making $D=G|_Y$ a five-point block. Write $B\subseteq Y$ for its five vertices. Other vertices of $Y$ may still have neighbors in $I$. Since $H^2$ has no terms with three variables in $Y$, every row of $G$ into $Y$ from $I$ annihilates $D$ and vanishes.

Write $I=\{1,2\}$. Then
\[
    G=D+\alpha x_1x_2,\qquad
    H=x_v\ell+\beta x_1x_2+(\ell_1x_1-\ell_2x_2)k
\]
for a linear form $k$ on all of $Y$. Indeed $\ell H_0=0$ gives $\ell_1 H_{2j}+\ell_2 H_{1j}=0$ for every $j\in Y$. Comparing coefficients of $x_1x_2$ in $G^2=H^2$ gives $\alpha D=-\ell_1\ell_2 k^2$. If $\alpha\ne0$, all five coefficients of $k$ on $B$ are nonzero since $D$ contains every pair in $B$. Squaring the identity gives $k^4=0$ since $D^2=0$. Yet on any four of these variables the coefficient in $k^4$ is $4!$ times the product of their four nonzero coefficients in $k$, and $4!\ne0$. Thus $\alpha=0$, so $G=D$ and $H^2=G^2=0$.

To recover the graph, observe that the two square-zero forms have the same union graph as $P,Q$. If $\tau\ge8$, Lemma~\ref{sq} requires two five-point blocks, necessarily disjoint since their covers could otherwise share a vertex. If a fractional matching has weight greater than four, assign each edge of positive fractional matching weight to one of the forms containing it. One form receives weight greater than two and is a five-point block. The other receives weight greater than $4-5/2=3/2$, so contains two disjoint edges, since a pairwise intersecting graph is a star or a triangle. Lemma~\ref{sq} gives the claimed alternatives, as at least nine vertices are needed. Interchanging $H,G$ merely changes the sign of $\lambda$.
\end{proof}

\par\medskip\noindent\textbf{Pairs and triples.}\enspace
Combining the examples in Section~\ref{sec:problem} gives $\tau(2,3)\ge11$. Over $\mathbb C$ take disjoint five-point blocks $D,E$. On four new vertices let $R$ have opposite-edge weights $1,1,-2$ and let $s$ be the sum of their variables. As in Pouzet's example, $Rs=0$. The nonzero quadratic $D+E+R$ and cubic $(D-E)s$ therefore have zero product. The quadratic alone requires $4+4+3=11$ cover vertices. Each triple contains an edge of $D$ or $E$, so the same cover works for both forms. In follow-up work \cite[Theorem~1]{follow} we prove that eleven points always suffice for pairs and triples and sixteen for pairs and four-sets. Both bounds are sharp over $\mathbb C$. We also improve the general bounds for pairs and $q$-sets.

\para{Concurrent work.}
Cai's preprint \cite{cai} appeared concurrently with the first version of this note. In characteristic zero Cai proves $\tau(2,q)\le6q+1$ and the sharp cover bound $4r$ for quadratics $P$ with $P^{r+1}=0$. Cai uses the same five-point block \cite[Eq.~(5)]{cai} and reports that it also appears in an unpublished companion manuscript on two quadratics and degree doubling \cite[p.~2]{cai}. We have not seen that manuscript. The block's matrix also appears in Di\c{t}\u{a} \cite[Eq.~(18), $b=1$]{dita}.

\par\smallskip\noindent
For exact checks of the examples and finite-field rank tests for the first equation in \eqref{eq:gram}, see \texttt{README.txt}. The proofs require no computation.

\bibliographystyle{amsplain}
\makeatletter
\renewcommand{\@biblabel}[1]{[#1]}
\makeatother
\bibliography{bib}
\end{document}